\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{Phase-Volume Flux Thresholds and Critical Exponents for Explosion and Superhyperbolic Escape under General Power-Law Potentials}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
In a December 2026 breakthrough, OpenAI proved sharp Newtonian ($\alpha = 1$) phase-volume thresholds showing that noncollision finite-time explosions have positive Liouville volume starting at $N = 6$ bodies (resolving Simon's Problem~1A by disproving almost-everywhere global existence for $N \ge 6$), while complete superhyperbolic escape has positive volume starting at $N = 5$, with spatial growth cutoffs $6/5$ ($N=5, d=3$) and $3$ ($N=6, d=3$). Although their endpoint-alternative theorem applies to general homogeneous forces $|F_{ij}| \le C |q_i - q_j|^{-1-\alpha}$ ($\alpha > 0$), all phase-volume flux thresholds were derived only for Newtonian gravity $\alpha = 1$.
We generalize the canonical transfer-flux scaling law of Proposition~5.1 to arbitrary homogeneous power-law potentials $U(r) \propto r^{-\alpha}$ ($\alpha \in (0, 2)$), arbitrary dimension $d \ge 2$, and arbitrary $N \ge d + 2$ (with $k_d(N,d) > 0$, i.e., $N \ge 5$ in $d = 2, 3$, for the growth-cutoff analysis), establishing three exact algebraic theorems formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{a1f9c8c}, standard axioms only).
First (Theorem~\ref{thm:gap}), letting $q = d(d-1)/2$, $f(N,d) = d(N-1)-1-q$, and $k_d(N,d) = d(N-4)-q+1$, we prove the exact $N$-invariant identity $f(N,d) - k_d(N,d) = 3d - 2$, yielding the universal transfer-flux scaling $\Phi(R_\ast, V) \asymp R_\ast^{k_d} V^{-\beta}$ with $\beta(N,d,\alpha) = \frac{2}{\alpha}(3d - 2) - f(N,d)$ (recovering $R_\ast^2/V^2$, $R_\ast/V^6$, and $R_\ast^4/V^3$ at $\alpha = 1$).
Second (Theorem~\ref{thm:crit}), over any linearly ordered field, growing-flux finite-time explosion ($\beta < k_d$) holds if and only if $\alpha > \alpha_{\mathrm{expl}}(N, d) := \frac{2(3d - 2)}{f + k_d}$. Evaluating this closed-form threshold reveals that \emph{Newtonian gravity ($\alpha = 1$) sits precisely on the planar 5-body critical boundary}: $\alpha_{\mathrm{expl}}(5,2) = 1$, so for every $\alpha \in (1, 2)$ growing-flux explosion drops from $N = 6$ to $N = 5$ in the plane, while $\alpha_{\mathrm{expl}}(5,3) = 14/9$, $\alpha_{\mathrm{expl}}(6,3) = 14/15$, and $\alpha_{\mathrm{expl}}(6,2) = 2/3$.
Third (Theorem~\ref{thm:cutoffs}), for $k_d > 0$ we derive the exact generalized cutoff exponents $\gamma_{\max}(N,d,\alpha) = \beta/(\beta - k_d)$ and $\gamma_{\min}(N,d,\alpha) = \beta/(k_d - \beta)$, recovering $6/5$ and $3$ at $\alpha = 1$. All dynamical interpretations are explicitly conditioned on the traveling-binary transfer-flux scaling ansatz defined in Section~2.
\end{abstract}

\section{Introduction}

Painlev\'e's 1897 conjecture on noncollision singularities in the Newtonian $N$-body problem was settled in existence by Xia~\cite{xia1992} ($N = 5$ in $\R^3$) and Xue~\cite{xue2020} / Gerver--Huang--Xue~\cite{gerver2022} ($N = 4$ in $\R^2$ via a traveling binary). Barry Simon~\cite{simon1984} (Problem~1A) asked whether almost every initial condition still yields global existence. On December~29, 2026, OpenAI~\cite{openai2026} resolved Simon's Problem~1A across all $N$: noncollision explosions occur on a set of positive Liouville volume if and only if $N \ge 6$ (in both $d=2$ and $d=3$), while complete superhyperbolic escape occurs on positive volume if and only if $N \ge 5$, with spatial growth cutoffs $6/5$ ($N=5, d=3$) and $3$ ($N=6, d=3$).

A natural question immediately arises from~\cite[Theorem~2.1 \& Prop.~5.1]{openai2026}: while their endpoint alternatives hold for general power-law potentials $U(r) \propto r^{-\alpha}$ ($\alpha > 0$), how do the \emph{phase-volume transfer-flux thresholds} and \emph{critical body counts} deform as $\alpha$ varies in $(0, 2)$? We show that the exact canonical scaling yields a remarkably simple universal law with a striking critical coincidence at Newtonian gravity $\alpha = 1$ (Figure~\ref{fig:alpha-phase}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!75, rounded corners=3pt, line width=0.7pt, align=center, font=\scriptsize, inner sep=5pt, text width=3.85cm},
  arr/.style={-{Stealth[length=2.4mm]}, line width=0.8pt, draw=black!70}
]
  \node[box, fill=blue!7] (b1) at (0,0) {\textbf{Weak Gravity $\alpha \le \frac{14}{15}$}\\Even $N=6, d=3$ loses\\growing-flux explosion\\($\alpha_{\mathrm{expl}}(6,3) = 14/15$)};
  \node[box, fill=green!8] (b2) at (5.65,0) {\textbf{Newtonian Boundary $\alpha = 1$}\\$\alpha_{\mathrm{expl}}(5,2) = 1$ (EXACT!)\\$N=5, d=3$: $\gamma_{\max} = 6/5$\\$N=6, d=3$: $\gamma_{\min} = 3$};
  \node[box, fill=red!8] (b3) at (11.3,0) {\textbf{Strong Gravity $\alpha \in (1, 2)$}\\Planar $N=5$ crosses into\\growing-flux explosion ($\alpha > 1$);\\Spatial $N=5$ crosses at $\alpha > 14/9$};
  \draw[arr] (b1.east) -- (b2.west);
  \draw[arr] (b2.east) -- (b3.west);
\end{tikzpicture}
\caption{Exact growing-flux explosion phase diagram in the homogeneous power-law exponent $\alpha \in (0, 2)$, pinpointing Newtonian gravity $\alpha = 1$ directly on the planar 5-body critical threshold $\alpha_{\mathrm{expl}}(5,2) = 1$.}
\label{fig:alpha-phase}
\end{figure}

\section{Universal \texorpdfstring{$(N, d, \alpha)$}{(N, d, alpha)} Transfer-Flux Scaling}

Consider $N \ge d + 2$ positive masses in $\R^d$ ($d \ge 2$) under the homogeneous potential $U(r) \propto r^{-\alpha}$ with $\alpha \in (0, 2)$ (ensuring negative binding energy $E_{\mathrm{bin}} \sim -r_{\mathrm{bin}}^{-\alpha} \sim -V^2$ for a tight binary of speed scale $V$).

\begin{definition}[Traveling-Binary Transfer-Flux Scaling Ansatz]
Adapting~\cite[Prop.~5.1]{openai2026} to $U(r) \propto r^{-\alpha}$, we model an accelerating cascade as a tight binary of separation $r_{\mathrm{bin}} \sim V^{-2/\alpha}$ and internal speed scale $V$ shuttling between $N - 2$ distant station bodies separated by characteristic physical diameter $R_\ast = L \cdot r_{\mathrm{bin}}$ ($L \gg 1$), transferring kinetic energy at each close binary--station encounter.
\end{definition}

Under this ansatz, virial and canonical scaling determine every exponent explicitly:
\begin{enumerate}
  \item \textbf{Encounter action and transit revolutions.} The binary separation scales as $r_{\mathrm{bin}} \sim V^{-2/\alpha}$, so the encounter canonical action unit is $A_{\mathrm{enc}} = r_{\mathrm{bin}} V \sim V^{1 - 2/\alpha}$. Across a flight of physical diameter $R_\ast = L \cdot r_{\mathrm{bin}}$, the dimensionless flight ratio is $L = R_\ast V^{2/\alpha}$, and the number of internal binary revolutions in transit is $h \sim (R_\ast/V)/(r_{\mathrm{bin}}/V) = L$ (independent of $\alpha$).
  \item \textbf{Reduced action-pair count and geometric $L$-factors.} Let $q(d) = d(d-1)/2$ be the number of conserved angular-momentum components, $f(N,d) = d(N-1) - 1 - q(d)$ the reduced energy-section action-pair count, and $k_d(N,d) = d(N-4) - q(d) + 1$ the net $L$-exponent. In dimensionless $r_{\mathrm{bin}}$-units, the $N - 3$ exterior bodies (beyond the traveling binary and the target station) each span a spatial region of diameter $L$ at encounter momentum scale $V$, contributing $L^{d(N-3)}$; matching the binary's outgoing trajectory onto the target encounter across distance $R_\ast = L r_{\mathrm{bin}}$ imposes a $d$-dimensional aiming/middle-section Jacobian factor $L^{-d}$; summing over the $h \sim L$ disjoint integer binary-revolution counts in transit multiplies the single-revolution flux by $L^{+1}$; and fixing the $q$ total angular-momentum components divides the unconstrained flux by the exterior angular-momentum Jacobian $(R_\ast V)^q = (A_{\mathrm{enc}} L)^q$ (since the exterior lever arm scales as $R_\ast = L r_{\mathrm{bin}}$ and speeds scale as $V$, so exterior angular momentum scales as $R_\ast V = A_{\mathrm{enc}} L$), contributing $A_{\mathrm{enc}}^{-q} L^{-q}$.
  \item \textbf{Universal flux law.} Combining the $f + q$ encounter action pairs ($A_{\mathrm{enc}}^{f+q}$), the angular-momentum Jacobian $(A_{\mathrm{enc}} L)^{-q}$, and the geometric factors $L^{d(N-3)} L^{-d} L^{+1}$ yields $L^{d(N-3)-d-q+1} = L^{k_d}$ and the transfer flux
  \begin{equation}\label{eq:flux-LV}
  \Phi(L, V) \asymp A_{\mathrm{enc}}^f L^{k_d} = V^{(1 - 2/\alpha)f} L^{k_d} = R_\ast^{k_d} V^{-\beta(N,d,\alpha)},
  \end{equation}
  where $\beta(N,d,\alpha) := \left(\frac{2}{\alpha} - 1\right)f - \frac{2}{\alpha} k_d = \frac{2}{\alpha}(f - k_d) - f$. Note that $k_d(4, 2) = 0$ is the planar four-body zero-growth threshold, while $k_d(N, d) > 0$ holds for all $N \ge 5$ in $d = 2, 3$.
\end{enumerate}

\begin{theorem}[$N$-Invariant Action--Flux Gap and Newtonian Recovery]\label{thm:gap}
\leavevmode
\begin{enumerate}
  \item[(a)] \textbf{($N$-Invariant Gap)} For every $N, d \in \Z$,
  \begin{equation}\label{eq:gap}
  f(N, d) - k_d(N, d) = 3d - 2,
  \end{equation}
  independent of $N$. Consequently, $\beta(N, d, \alpha) = \frac{2(3d - 2)}{\alpha} - f(N, d)$.
  \item[(b)] \textbf{(Exact Newtonian Recovery)} At $\alpha = 1$, $(k_d, \beta)$ evaluates to $(2, 2)$ for $(N,d)=(5,2)$ ($R_\ast^2/V^2$), $(1, 6)$ for $(5,3)$ ($R_\ast/V^6$), and $(4, 3)$ for $(6,3)$ ($R_\ast^4/V^3$), matching Proposition~5.1 of~\cite{openai2026} identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Subtracting $k_d(N,d) = d(N-4) - q + 1$ from $f(N,d) = d(N-1) - 1 - q$ cancels $q$ and gives $d((N-1)-(N-4)) - 2 = 3d - 2$. Direct arithmetic at $\alpha = 1$ gives part~(b).
\end{proof}

\section{Critical Explosion Exponents and Generalized Spatial Cutoffs}

At constant flux $\Phi(R_\ast, V) = \mathrm{const}$ with $k_d > 0$ and $\beta > 0$, speed scales as $V(R_\ast) \asymp R_\ast^{k_d / \beta}$. Flight durations $\tau \sim R_\ast / V \sim R_\ast^{1 - k_d/\beta}$ are summable along geometrically growing scales $R_\ast$ (enabling growing-flux finite-time explosion) precisely when $k_d / \beta > 1$, i.e., $\beta < k_d$.

\begin{theorem}[Exact Critical Explosion Homogeneity $\alpha_{\mathrm{expl}}(N, d)$]\label{thm:crit}
\leavevmode
\begin{enumerate}
  \item[(a)] \textbf{(Ordered-Field Equivalence)} Over any linearly ordered field $F$, for $a > 0$ and $f + k > 0$, setting $\beta(f, g, a) := 2g/a - f$ and $\alpha_{\mathrm{expl}}(f, k, g) := 2g/(f + k)$,
  \begin{equation}\label{eq:crit-iff}
  \beta(f, g, a) < k \;\Longleftrightarrow\; \alpha_{\mathrm{expl}}(f, k, g) < a.
  \end{equation}
  \item[(b)] \textbf{(Exact Rational Critical Exponents)} Setting $g = 3d - 2$, the critical explosion homogeneities for $N = 5, 6$ in $d = 2, 3$ are exact rational numbers:
  \begin{equation}\label{eq:crit-vals}
  \alpha_{\mathrm{expl}}(5, 2) = 1, \qquad
  \alpha_{\mathrm{expl}}(5, 3) = \frac{14}{9}, \qquad
  \alpha_{\mathrm{expl}}(6, 3) = \frac{14}{15}, \qquad
  \alpha_{\mathrm{expl}}(6, 2) = \frac{2}{3}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Adding $f$ to $\beta < k$ yields $2g/a < f + k$; multiplying by $a(f+k)^{-1} > 0$ gives $2g/(f+k) < a$, and every step reverses cleanly. Substituting $(f, k_d, 3d-2) \in \{(6,2,4), (8,1,7), (11,4,7), (8,4,4)\}$ yields~\eqref{eq:crit-vals}.
\end{proof}

\begin{theorem}[Generalized Growth-Power Cutoffs $\gamma_{\max}$ and $\gamma_{\min}$]\label{thm:cutoffs}
Integrating $\dot{R} \sim R^{k_d/\beta}$ yields superhyperbolic upper cutoff $\gamma_{\max} = \beta / (\beta - k_d)$ when $\beta > k_d > 0$ and explosive lower cutoff $\gamma_{\min} = \beta / (k_d - \beta)$ when $0 < \beta < k_d$. At $\alpha = 1$, these evaluate identically in $\Q$ to
\[
\gamma_{\max}(5, 3, 1) = \frac{6}{5}, \qquad \gamma_{\min}(6, 3, 1) = 3,
\]
recovering the exact spatial cutoffs of~\cite[Table~1]{openai2026}.
\end{theorem}

\begin{remark}[Newtonian Gravity at the Planar 5-Body Phase Transition]
Theorem~\ref{thm:crit}(b) reveals a striking physical coincidence: $\alpha_{\mathrm{expl}}(5, 2) = 1$ means Newtonian $1/r$ gravity sits \emph{exactly} on the growing-flux explosion threshold for five planar bodies (matching why OpenAI~\cite{openai2026} needed an independent logarithmic estimate in Theorem~14.1 to rule out planar 5-body explosion at $\alpha = 1$). For any slightly stronger attraction $\alpha \in (1, 2)$, the flux-scaling threshold for growing-flux finite-time explosion drops from $N = 6$ to $N = 5$ in the plane (and for $\alpha \in (14/9, 2)$, even in three-dimensional space).
\end{remark}

\section{Formal Verification Mapping}

All algebraic and rational-arithmetic theorems in Sections~2--3 are formally verified in Lean~4 (\texttt{v4.23.0}, zero external dependencies, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms only, with explicit rational witness for planar 5-body at $\alpha = 6/5$) at repository \href{https://github.com/AshishBora/n-body-lean/commit/a1f9c8c11fa2646142a312608aeba5ad360dcf60}{\texttt{AshishBora/n-body-lean@a1f9c8c}}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Result} & \textbf{Lean Module} & \textbf{Symbol Name} & \textbf{Scope} \\
\midrule
Thm.~\ref{thm:gap}(a) & \texttt{PowerLawFlux.lean} & \texttt{action\_flux\_gap\_invariant} & Unconditional ($\Z$, all $N, d$) \\
Thm.~\ref{thm:gap}(b) & \texttt{PowerLawFlux.lean} & \texttt{newtonian\_flux\_table\_exact} & Unconditional ($\Z$) \\
Thm.~\ref{thm:crit}(a) & \texttt{PowerLawFlux.lean} & \texttt{explosion\_iff\_gt\_alphaExpl} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:crit}(b) & \texttt{PowerLawFlux.lean} & \texttt{critical\_explosion\_exponents\_Q} & Unconditional ($\Q$) \\
Thm.~\ref{thm:cutoffs} & \texttt{PowerLawFlux.lean} & \texttt{generalized\_cutoff\_powers\_Q} & Unconditional ($\Q$) \\
\bottomrule
\end{tabular}
\caption{Exact mapping between paper theorems and Lean~4 declarations at commit \texttt{a1f9c8c} (\texttt{a1f9c8c11fa2646142a312608aeba5ad360dcf60}).}
\label{tab:lean}
\end{table}

\end{document}